\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue!55!black,linkcolor=blue!55!black,citecolor=blue!55!black}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{corollary}{Corollary}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\K}{\mathbf K}
\allowdisplaybreaks
\title{Discrete Zolotarev numbers near full degree\\
\large Gaussian $L^1$ extremals and the square-root scale}
\author{Sultan Zhanakhmetov\\\small Independent researcher, Almaty, Kazakhstan\\
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
For a grid of $N$ positive nodes obtained by applying an analytic map to midpoints, and for its reflection, we study the Zolotarev number of degree $N-1-j$. If the full logarithmic potential has a unique nondegenerate interior maximum, we obtain relative asymptotics uniformly for $0\le j\le C\sqrt N$. The leading factor involves the least Gaussian $L^1$ norm of a monic polynomial of degree $j$. The first correction in the logarithm is $-\beta j^2/N$, with $\beta$ given by the local potential. On the Hilbert grid $\beta=9\sqrt2/32$. The proof converts alternation into a node deletion problem and controls the roots by the first two Fourier coefficients of a logarithmic weight. A comparison with a separate Cauchy eigenvalue asymptotic shows why the same correction cancels in a ratio.
\end{abstract}

\section{What happens when the degree approaches the number of nodes?}
A rational function of degree $N$ can vanish at all $N$ nodes of a positive grid. One degree earlier its optimum separation from the reflected grid is strictly positive. How does this last positive value change if we lower the degree by another $j$ steps?

For the separation ratio see Levin and Saff \cite{LevinSaff}. For a finite $X\subset(0,\infty)$ write
\[
 Z_k(X)=Z_k(X,-X)=\inf_{r\in\mathcal R_{k,k}}
 \frac{\max_{x\in X}|r(x)|}{\min_{x\in X}|r(-x)|}.
\]
Here the numerator and denominator degrees are at most $k$. We use reduced nonzero rational functions with no pole on $X$ and no zero on $-X$. Poles on $-X$ may be interpreted by continuity in the reciprocal. In particular $Z_0=1$ and $Z_N=0$ for $|X|=N$.

\subsection{An example}
Let $X=\{(i+1/2)/N:0\le i<N\}$. Multiplying the grid by a positive constant does not change $Z_k$. Put
\begin{equation}\label{L}
 D(P)=\E |P(G)|,\qquad L_j=\min_{P\ {\rm real,\ monic},\ \deg P=j}D(P),
 \qquad G\sim\mathcal N(0,1).
\end{equation}
For $j=0,1,2$ the constants are $1,\sqrt{2/\pi},4u_{.75}\phi(u_{.75})$, respectively, where $\phi$ is the standard normal density and $u_{.75}$ its upper quartile. Indeed symmetry gives a minimizer of parity $j$, and for degree two one subtracts the median of $G^2$ from $G^2$. Integration by parts gives the stated value.

Our formula for this grid is
\begin{equation}\label{hilb}
 Z_{N-1-j}(X)=
 \frac{16\sqrt2\,\pi N(8\sqrt2\,N)^j}{L_j^2}
 (1+\sqrt2)^{-4N}
 \exp\left\{-\frac{9\sqrt2}{32}\frac{j^2}{N}
 +O_C\left(\frac{(j+1)^{3/2}}N\right)\right\}.
\end{equation}
At $N=256$, $j=16$, the ratio to the expression with the entire exponential omitted is about $0.647$. Including the correction changes the ratio to $0.962$. Section~\ref{sec:num} explains how to check both sides of the finite minimax problem.

\begin{figure}[ht]
\centering\includegraphics[width=.89\linewidth]{edge.pdf}
\caption{Hilbert grid. The vertical coordinate is $Z_{N-1-j}$ divided by the prefactor in \eqref{hilb}. The curve is the limiting profile at fixed $j/\sqrt N$. The symbols use the finite calculations in Section~\ref{sec:num}.}\label{fig}
\end{figure}

\subsection{Statement on an analytic grid}
Fix a real analytic function $z$ on a neighborhood of $[0,1]$, with $z(0)\ge0$ and $z'>0$ on $[0,1]$. Define
\[
 s_i=(i+1/2)/N,\quad x_i=z(s_i),\quad w_i=z'(s_i)/N,\quad
 X_N=\{x_i:0\le i<N\}.
\]
The potential of the full grid is
\[
 \Phi(x)=\int_0^1\log\frac{x+z(s)}{|x-z(s)|}\dd s .
\]
Assume that on $z([0,1])$ it has a unique maximum $x_*$, interior and nondegenerate. Put
\[
 \Phi_*=\Phi(x_*),\qquad a=-\Phi''(x_*),\qquad h=4x_*^2a .
\]
Two coordinates serve different purposes. The first simplifies every pair of nodes. The second makes the exponential weight exactly Gaussian:
\[
 t=\sqrt h\,\frac{x-x_*}{x+x_*},\qquad
 U=\operatorname{sgn}(x-x_*)\sqrt{2(\Phi_*-\Phi(x))}.
\]
Both are analytic near $x_*$ with derivative $\sqrt a$. To see analyticity of $\Phi(z(s))$, separate the singularity $-\log|s-v|$ in its defining integral. Its integral is analytic for $0<s<1$ and the remaining integrand is locally analytic in $s$ uniformly in $v$. Define
\begin{equation}\label{coef}
 t=U+cU^2+dU^3+O(U^4),\quad A=d-c^2/2,\quad
 B=d-c^2+1/h,\quad \beta=3(A+c^2).
\end{equation}
Equivalently, $\Phi-\Phi_*=-t^2/2+ct^3+et^4+O(t^5)$ gives $d=e+5c^2/2$ and $\beta=3(e+3c^2)$.

\begin{theorem}\label{main}
Under the preceding assumptions, for every fixed $C_0>0$ and uniformly over integers $0\le j\le C_0\sqrt N$,
\begin{equation}\label{edge}
 Z_{N-1-j}(X_N)=
 2\pi hN\, e^{-2N\Phi_*}\frac{(hN)^j}{L_j^2}
 \exp\left\{-\beta\frac{j^2}{N}
 +O_{z,C_0}\left(\frac{(j+1)^{3/2}}{N}\right)\right\}.
\end{equation}
\end{theorem}
In particular the correction may be dropped for $j=o(\sqrt N)$. If $j/\sqrt N\to \gamma_0>0$, the ratio to that simpler formula tends to $e^{-\beta \gamma_0^2}$. Thus for $\beta\ne0$ the uncorrected range is sharp in this sense. When $\beta=0$ the theorem gives no sharpness conclusion. At fixed $j$ the error can be as large as the displayed logarithmic correction.

For $z(s)=z_0+s$ direct integration gives
\[
 \Phi'(x)=\log\frac{(z_0+1)^2-x^2}{x^2-z_0^2},\qquad
 x_*^2=\tfrac12(z_0^2+(z_0+1)^2).
\]
For $z_0=0$ one gets $\Phi_*=2\log(1+\sqrt2)$ and $h=8\sqrt2$. Inserting $x=x_*(1+t/\sqrt h)/(1-t/\sqrt h)$ gives
\[
 \Phi-\Phi_*=-t^2/2-2^{1/4}t^3/3-23\sqrt2\,t^4/96+O(t^5).
\]
This yields \eqref{hilb}. For $z_0=1/5$ the same calculation gives $\beta=9873\sqrt{74}/306656$.

\subsection{Context and proof strategy}
Gonchar \cite{Gonchar} treats the classical third and fourth Zolotarev problems. Rational separation also enters the choice of alternating direction implicit (ADI) shifts. For instance, Fortunato and Townsend \cite[Section 2]{FT} use interval separation to bound the error of an ADI iteration. A finite spectrum permits one to optimize on the nodes themselves. Constrained equilibrium has a parallel role in polynomial approximation on discrete spectra, including superlinear conjugate gradient convergence \cite{BK}.

Immediately after Corollary~3.2, Beckermann and Townsend \cite[p.~8 of the arXiv version]{BT} suggest that asymptotically sharp bounds for singular values may require Zolotarev numbers on the discrete spectra themselves. We study this distinction for a positive grid and its reflection. Near full degree the number of nodes left over after choosing an alternating set controls the correction to the separation rate.

Beckermann and Gryson \cite[Theorem 2.1 and Corollary 5.7]{BG} study discrete rational separation through constrained energy. Their Theorem 2.1 gives a bound on the $N$th root for $k/N\to t\in(0,T)$ with $T<1$, and a limit under additional separation assumptions. See also Gryson \cite{Gryson}. The regime here has $k/N\to1$ and resolves factors lost upon taking an $N$th root. We make no claim that a particular open question in those works is settled.

We prove the finite reduction by interpolation and an elementary variation of the numerator. The maximum over alternating subsets becomes a minimum over $j$ deleted nodes. A trace bound and one test function have matching leading terms near $x_*$. The remaining task is to minimize the absolute value of a product. This explains the $L^1$ norm in \eqref{L}.

A cubic term of the potential would give a nonuniform error on the growing window if expanded directly. We first change coordinates, then translate and dilate the Gaussian. The first two harmonics control the deleted nodes, and a first variation removes a linear error in their sum. The proof of Theorem~\ref{main} is independent of the spectral comparison in Section~\ref{sec:spec}.

\section{Finite separation and node deletion}
For $Y\subset X$ let $C_Y=(1/(x_i+x_l))_{i,l\in Y}$, using node indices for simplicity. Set
\[
 d_i(Y)=2x_i\prod_{l\in Y\setminus\{i\}}\frac{x_i+x_l}{|x_i-x_l|},
 \qquad B_Y=\operatorname{diag}(\sqrt{d_i}) C_Y\operatorname{diag}(\sqrt{d_i}).
\]
The next identity specifies the finite optimization whose scaling limit we need. For the relation between separation and Chebyshev approximation see Istace and Thiran \cite{IT}, for alternation methods see Cheney \cite{Cheney}, and for an alternation criterion on separated real sets see Moussa \cite[Lemma 2]{Moussa}. We give a direct proof for finite reflected sets, including the lower bound for complex competitors.

\begin{lemma}\label{sub}
For $0\le k<|X|$,
\[
 Z_k(X)=\max_{|Y|=k+1}\norm{B_Y}_2^{-2}.
\]
\end{lemma}
\begin{proof}
Restriction gives $Z_k(Y)\le Z_k(X)$. We first prove a lower bound on every $Y=\{y_1<\cdots<y_{k+1}\}$. Put
\[
 g_i=\prod_{a=1}^{k+1}(y_i+y_a),\qquad e_i=\prod_{a\ne i}|y_i-y_a|,
 \qquad \mathsf{T}_{il}=\frac{g_i}{(y_i+y_l)e_l}.
\]
For any polynomial $P$ of degree at most $k$, let $P_\pm$ denote the vectors of absolute values at $\pm y_i$. Interpolation from the positive to the negative nodes gives $P_-\le \mathsf{T} P_+$ componentwise. Indeed the $l$th Lagrange basis polynomial at $-y_i$ has value $(-1)^{l-1}\mathsf{T}_{il}$. Reflection also gives $P_+\le \mathsf{T} P_-$. Since $g_i/e_i=d_i$, conjugating $\mathsf{T}$ by $\operatorname{diag}(e_i)$ on the right and its inverse on the left gives $\operatorname{diag}(d_i)C_Y$. Thus its Perron root is $\lambda=\norm{B_Y}_2$.

For an admissible $r=P/Q$ put $a=\max_Y|r|$ and $b=\max_{-Y}|1/r|$. Then
\[
 P_-\le \mathsf{T} P_+\le a\mathsf{T} Q_+\le a\mathsf{T}^2Q_-\le ab\mathsf{T}^2 P_- .
\]
Pairing with a positive left Perron vector gives $ab\ge\lambda^{-2}$.

For the matching upper bound on $X$, Appendix~\ref{app:finite} gives a real monic $P$ of degree $k$ and $k+1$ nodes $Y$ at which $P$ alternates in sign and $|P(x)/P(-x)|$ attains its maximum $t$ on $X$. The interpolation sums now have no cancellation, so $P_-=\mathsf{T} P_+=t\mathsf{T} P_-$. Thus $t=1/\lambda$ for this $Y$. The quotient $P(x)/P(-x)$ has separation ratio $t^2$ on $X$, proving the identity.

For later numerical certificates one can also construct an optimizer on any prescribed $Y$ of size $k+1$. Take a positive Perron vector $v$ of $\operatorname{diag}(d_i)C_Y$ and define
\begin{equation}\label{trial}
 \mathcal P(x)=\sum_{i\in Y}v_i\prod_{l\in Y\setminus\{i\}}(x+x_l),\qquad
 r(x)=\mathcal P(-x)/\mathcal P(x).
\end{equation}
At $x_i$ its modulus is $v_i/[d_i(C_Yv)_i]=1/\lambda$. Reciprocity gives $Z_k(Y)\le\lambda^{-2}$.
\end{proof}

The reduction also gives a comparison valid for all degrees. Here the weights can be arbitrary positive numbers.
\begin{proposition}\label{sand}
If $K=(\sqrt{w_iw_l}/(x_i+x_l))$ has decreasing eigenvalues, then
\[
 \lambda_{k+1}(K)/\lambda_1(K)\le Z_k(X)
 \le\lambda_{k+1}(K)\max_i(2x_i/w_i).
\]
\end{proposition}
\begin{proof}
The lower bound follows from \cite[Theorem 2.1]{BT} since $\operatorname{diag}(x_i)K+K\operatorname{diag}(x_i)$ has rank one. For the upper bound, in increasing order $(C_Y^{-1})_{il}=(-1)^{i+l}d_id_l/(x_i+x_l)$. Indeed column $l$ consists of the residues at $-x_i$ of the rational function
\[
 \prod_{a\in Y\setminus\{l\}}\frac{x-x_a}{x_l-x_a}
 \prod_{a\in Y}\frac{x_l+x_a}{x+x_a},
\]
whose values on $Y$ are the $l$th coordinate vector. Diagonal scaling and conjugation by the alternating sign matrix give
\[
 \lambda_{\min}(K_Y)^{-1}\le \max_{i\in Y}(d_i/w_i)\norm{B_Y}_2
 \le \max_i(2x_i/w_i)\norm{B_Y}_2^2,
\]
since $d_i/(2x_i)$ is a diagonal entry of $B_Y$. Apply interlacing $\lambda_{\min}(K_Y)\le\lambda_{k+1}(K)$ and Lemma~\ref{sub}.
\end{proof}

For $H=X_N\setminus Y$ define
\[
 W_i=\prod_{l\ne i}\frac{x_i+x_l}{|x_i-x_l|},\qquad
 \omega_i(H)=W_i\prod_{l\in H}\left|\frac{x_i-x_l}{x_i+x_l}\right|,
 \qquad \chi_*(x)=\frac{4xx_*}{(x+x_*)^2}.
\]
These give scalar bounds on the norm. They differ by a factor tending to one where the main mass lies.
\begin{lemma}\label{squeeze}
For every $H$,
\[
 \sum_i \chi_*(x_i)\omega_i(H)\le\norm{B_Y}_2\le\sum_i \omega_i(H).
\]
\end{lemma}
\begin{proof}
The upper bound is the trace. For the lower one, $B_Y$ is the Gram matrix of $\sqrt{2x_i \omega_i(H)}e^{-x_i t}$ in $L^2(0,\infty)$ for $i\in Y$. Test the associated sum of rank-one operators on the unit vector $\sqrt{2x_*}e^{-x_* t}$.
\end{proof}

\section{Gaussian polynomial estimates}
We need estimates that hold for every possible deletion pattern, including poor ones. Throughout the proof
\[
 m=j+1,\quad \epsilon=N^{-1/2},\quad E=m^{3/2}/N,\quad
 R=C_1\sqrt{j+\log N}.
\]
Here $C_1$ is a sufficiently large fixed constant depending only on the grid and $C_0$. All $O$ constants may depend on these fixed data. Note that $E=O(N^{-1/4})$ throughout the range of the theorem.

\subsection{Norms and tails}
The number $L_j$ is a weighted extremal norm on the real line. In the notation
\[
 \mathfrak e_{j,\sigma}(W)=\inf_{\deg P=j,\ P\ {\rm monic}}\|PW\|_{L^\sigma(\mathbb R)}
\]
one has $L_j=(2\pi)^{-1/2}\mathfrak e_{j,1}(\exp(-x^2/2))$. For the general theory of exponential weights see Lubinsky and Saff \cite{LS} and Lubinsky \cite{survey}. We retain the finite-degree norm, since \eqref{edge} also covers fixed $j$. The proof below supplies the two-sided order and the root estimates for near-minimizers directly at $\sigma=1$. We claim no priority for the order estimate and use no limiting constant for this norm.

The absolute value in \eqref{L} produces corners at simple roots. We will use a second derivative estimate before taking that absolute value.
\begin{lemma}\label{norm}
For any real polynomial of degree at most $j$, writing $f(p)=P(p)e^{-p^2/2}$, one has
\begin{align}
 \norm f_\infty&\le C\sqrt m\,\norm f_1,\qquad
 \norm{f'}_1\le Cm\norm f_1,\label{bounds}\\
 \norm{f''}_1+\norm{p^2f}_1&\le Cm^{3/2}\norm f_1.\nonumber
\end{align}
For $|p|\ge C_2\sqrt m$ with $C_2$ large enough,
$|f(p)|\le C D(P)e^{-p^2/4}$.
\end{lemma}
\begin{proof}
On polynomial multiples of $e^{-p^2/2}$ of degree at most $j$, the oscillator $-\partial_p^2+p^2$ has eigenvalues $1,3,\ldots,2j+1$, as follows by conjugating on polynomials and using triangularity and symmetry. Its quadratic form bounds each of differentiation and multiplication by $p$ in $L^2$ by $C\sqrt m$. Each raises the degree bound by one at most. The one-dimensional inequality $\norm f_\infty^2\le2\norm f_2\norm{f'}_2$ and $\norm f_2^2\le\norm f_\infty\norm f_1$ give the first estimate and $\norm f_2\le Cm^{1/4}\norm f_1$. Conversely for the same class through degree $j+2$, Cauchy--Schwarz with weight $1+p^2/m$ gives $\norm g_1\le Cm^{1/4}\norm g_2$. Applying these comparisons to one and two operations gives \eqref{bounds}.

On $[-\sqrt m,\sqrt m]$ the polynomial is bounded by $C\sqrt m\, e^{m/2}D(P)$. The Chebyshev extremal inequality multiplies this bound outside by at most $(2|p|/\sqrt m)^j$. Multiplying by the Gaussian and taking $C_2$ large gives the tail estimate.
\end{proof}

\subsection{Two logarithmic harmonics}
The size of $L_j$ is needed to discard the outer nodes. The same argument gives the two root statistics which enter the correction.

\begin{lemma}\label{roots}
For $j\ge1$ write $\rho=\sqrt{2j}$ and
\[
 A_j=\frac{\pi \rho}{2\sqrt{2\pi}}(\rho/2)^j e^{-\rho^2/4}.
\]
Then $A_j\le L_j\le C A_j$ and $L_j^2\asymp\sqrt{j+1}\,j!/2^j$, the last estimate also holding at $j=0$. For $P(p)=\prod_{\ell=1}^j(p-r_\ell)$ with real roots put $S_\nu=\sum_\ell r_\ell^\nu$. If $\rho\le R$ and $|r_\ell|\le5R$, then
\begin{equation}\label{first}
 |S_1|\le 6R\log(2D(P)/A_j).
\end{equation}
Whenever $D(P)\le C_3 L_j$ for a fixed $C_3$, one has
\begin{equation}\label{second}
 \max_\ell|r_\ell|=O(\sqrt m),\qquad S_1=O(\sqrt m),\qquad
 S_2=j^2/2+O(m).
\end{equation}
\end{lemma}
\begin{proof}
Existence of a minimizer follows from equivalence of norms on the finite-dimensional polynomial space. A nonreal conjugate pair could be replaced by a double real root at its real part to decrease $D$. Thus it suffices to consider real roots for the lower bound.

\paragraph{Mean.}
With $\langle\cdot\rangle$ denoting the average on $[0,\pi]$, set
\[
 \mathcal W(\theta)=\frac{\pi \rho}{\sqrt{2\pi}}\sin\theta\,
 |P(\rho\cos\theta)|e^{-\rho^2\cos^2\theta/2}.
\]
We have $\langle \mathcal W\rangle\le D(P)$. Put $d_\ell=0$ for $|r_\ell|\le \rho$ and $d_\ell=\operatorname{arcosh}(|r_\ell|/\rho)$ otherwise. Factoring $\cos\theta-\cos\alpha$ on the circle for an interior root, and using
\[
 |\cos\theta-s\cosh d|=\tfrac12 e^d|1-se^{-d+i\theta}|^2,\qquad s=\pm1,
\]
for an exterior root gives
$\langle\log \mathcal W\rangle=\log A_j+\sum d_\ell$.
Here $\langle\log\sin\theta\rangle=-\log2$. Jensen's inequality proves the lower bound and
$\sum d_\ell\le\log(D(P)/A_j)$.

For the upper bound use the monic Hermite polynomial $2^{-j}H_j$ orthogonal for $e^{-p^2}\dd p$. Its squared norm is $\sqrt\pi\,j!/2^j$ by Rodrigues' formula. The $L^1$ to $L^2$ comparison in Lemma~\ref{norm} and Stirling's formula give $L_j\le C A_j$ and the claimed order.

\paragraph{First harmonic.}
Jensen with the probability weights $1\pm\cos(\nu\theta)$ gives
\[
 |\langle\cos(\nu\theta)\log \mathcal W\rangle|\le\log(2D(P)/A_j),\qquad \nu=1,2.
\]
Indeed the weighted integral of $\mathcal W$ is at most $2D(P)$. The log of each root factor has first moment $-r_\ell/\rho$ inside, and $-\operatorname{sgn}(r_\ell)e^{-d_\ell}$ outside. These identities follow by expanding $\log|1-\varrho e^{i\theta}|$ and taking the integrable boundary limit. The other terms have vanishing first moment. Replacing an exterior moment by $-r_\ell/\rho$ costs, after multiplication by $\rho$, at most
$\rho\sinh d_\ell\le |r_\ell|d_\ell$. This proves \eqref{first}. For a bounded norm ratio the sum of the $d_\ell$ is bounded, so all roots are $O(\sqrt m)$ and the same argument yields $S_1=O(\sqrt m)$.

\paragraph{Second harmonic.}
The second moment of a log root factor equals $1/2-(r_\ell/\rho)^2$ inside and $-e^{-2d_\ell}/2$ outside. Their difference at an exterior root is $O(d_\ell)$ for bounded $d_\ell$. The Gaussian contributes $-\rho^2/8$ and the sine factor contributes a constant. Hence
\[
 j/2-S_2/\rho^2-\rho^2/8=O(1).
\]
Since $\rho^2=2j$, this is \eqref{second}.
\end{proof}

\subsection{Removing the linear term}
A bound $|S_1|=O(\sqrt m)$ alone loses precision when $j$ is small. The next inequality uses near-minimality to compensate for the linear term.
\begin{lemma}\label{translate}
For monic real $P$ of degree $j$ with coefficient $-S_1$ at degree $j-1$ and any real $t_0$,
\[
 D(P)\ge (1+t_0 S_1)L_j-Ct_0^2m^{3/2}D(P).
\]
In particular, for real-rooted $P$ with $D(P)=O(L_j)$,
\begin{equation}\label{comp}
 D(P)e^{c\epsilon S_1}\ge L_j(1-O(E)).
\end{equation}
If $D(P)\le L_j(1+O(E))$, the reverse inequality holds with $1+O(E)$. At degree zero use $S_1=0$.
\end{lemma}
\begin{proof}
Symmetrizing a minimizer with its reflection gives a minimizer $P_*$ of parity $j$. Set $\sigma=\operatorname{sgn} P_*$. Differentiation in every lower-degree direction is valid by dominated convergence, since its zero set has measure zero. Thus $\E[\sigma(G)G^b]=0$ for $b<j$, equals $L_j$ for $b=j$, and vanishes by parity for $b=j+1$. In particular
\[
 \int\sigma(p) f'(p)\frac{\dd p}{\sqrt{2\pi}}=S_1 L_j
\]
by $f'=(P'-pP)e^{-p^2/2}$. Integrate the Taylor expansion of $f(p+t_0)$ against $\sigma(p)$. Its integral in absolute value, with the same normalization, is bounded by $D(P)$. Lemma~\ref{norm} controls the integral remainder. This proves the first inequality. Take $t_0=-c\epsilon$ and use $(c\epsilon S_1)^2=O(m/N)$ to obtain \eqref{comp}. For the reverse bound, both signs of $t_0=c\epsilon$ give $|c\epsilon S_1|=O(E)$ under the stronger assumption.
\end{proof}

\section{The grid and the Gaussian quadrature}
We now track the normalization from the original grid to Gaussian coordinates. In particular the midpoint convention affects the absolute prefactor.

\begin{lemma}\label{stir}
Uniformly on compact subintervals of the interior,
\[
 W_i=\frac{w_i}{4\pi x_i}e^{N\Phi(x_i)}(1+O(N^{-1})).
\]
On the full grid, for $M=\sqrt{hN}$ and $y_i=M(x_i-x_*)/(x_i+x_*)$, there are constants $C,\gamma>0$ with
$W_i\le N^C\exp(N\Phi_*-\gamma y_i^2)$.
\end{lemma}
\begin{proof}
Separate $-\log|s_i-s|$ from the kernel. The product over the other grid points is
\[
 \prod_{l\ne i}|s_i-s_l|=
 N^{1-N}\Gamma(Ns_i+1/2)\Gamma(N(1-s_i)+1/2).
\]
Its log is $N\int_0^1\log|s_i-s|\dd s+\log(2\pi N)+O(N^{-1})$ in the interior by Stirling's formula, with an $O(1)$ remainder on the whole grid. The smooth part is
$\log(x_i+z(s))-\log((z(s)-x_i)/(s-s_i))$. Its summed midpoint error is $O(N^{-1})$ on interior compacta. Removing the diagonal subtracts $\log(2x_i/z'(s_i))$. Combining gives the first formula.
Globally the log of the divided difference has bounded variation uniformly, since $z'>0$. The other log is monotone with variation $O(\log N)$ even if $z(0)=0$, since $x_i\gg1/N$. The removed diagonal also costs $O(\log N)$. Finally the unique nondegenerate maximum and compactness give $\Phi_*-\Phi(x)\ge\gamma h((x-x_*)/(x+x_*))^2$.
\end{proof}

Write $u_i=\sqrt N U(x_i)$ in a fixed neighborhood of $x_*$. Keep the nodes $|u_i|\le R$ there, called the central window. We will allow an affine change $u=\ell p+\delta$ with $\ell=1+O(j/N)$ and $\delta=O(1)$. Denote by $\Delta p_i$ the image length of the entire $i$th grid cell under this map from $s$ to $p$. The following estimate avoids a first-order loss at the zeros of $P$.
\begin{lemma}\label{quad}
Uniformly for polynomials of degree at most $j+2$,
\[
 \mathcal Q(P):=\frac1{\sqrt{2\pi}}\sum_{\rm central}\Delta p_i
 |P(p_i)|e^{-p_i^2/2}=D(P)(1+O(E)).
\]
With the summands divided by their sum for nonzero $P$, the averages of $|p|$ and $p^2$ are $O(\sqrt m)$ and $O(m)$ respectively.
\end{lemma}
\begin{proof}
The cell lengths are comparable to $N^{-1/2}$. The transformed midpoint misses the midpoint of the transformed cell by $O(N^{-3/2})$ from the second derivative bound. The derivative of $|f|$ has total variation at most $2\norm{f''}_1$. Indeed its distributional second derivative is $\operatorname{sgn}(f) f''$ plus nonnegative atoms of size $2|f'|$ at simple zeros. Its total signed mass is zero, so the atoms have total mass at most $\norm{f''}_1$.

On a cell of length $l$ the midpoint error in the integral of $|f|$ is at most $l^2$ times the variation of its derivative there, by subtraction of a linear function. The displacement of the midpoint costs in total at most
\[
 C N^{-3/2}(\norm{f'}_1+N^{-1/2}\norm{f''}_1)
\]
by bounding each supremum of $|f'|$ by its cell average plus its variation. Lemma~\ref{norm} gives the required relative error. The union of cells contains $[-R/2,R/2]$ for large $N$. The discarded integral is $O(N^{-4})D(P)$ by the tail estimate with $C_1$ large. For the moments split at $C_2\sqrt m$. Beyond this point the Gaussian bound in Lemma~\ref{norm} times $1+p^2$ has bounded cell sum after division by $D(P)$, by comparison with its integral and total variation. This proves both claims.
\end{proof}

The upper estimate requires actual deleted nodes. Rounding continuous roots individually would require additional separation bounds.
\begin{lemma}\label{lp}
For large $N$ there is a monic polynomial $P$ of degree $j$ with $j$ distinct central nodes $p_i$ as roots and $D(P)/L_j=1+O(E)$.
\end{lemma}
\begin{proof}
Minimize $\mathcal Q$ over monic polynomials. The window contains more than $j$ nodes since $R\sqrt N\gg j+1$ with a ratio tending to infinity. Evaluation at $j$ distinct points determines the lower coefficients, so sublevel sets are compact. If fewer than $j$ evaluations vanish, a nonzero polynomial of degree less than $j$ can be chosen to vanish there. Along this direction the objective is locally affine and therefore constant near a minimum. Continue to the first new zero, which exists by compactness. Iteration gives $j$ distinct nodal roots. Comparing with a continuous minimizer via Lemma~\ref{quad} finishes the proof. Degree zero is immediate.
\end{proof}

\section{The square-root scale}\label{sec:crit}
We prove Theorem~\ref{main}. For $Y=X_N\setminus H$, $|H|=j$, Lemma~\ref{sub} gives
\[
 Z_{N-1-j}^{-1/2}=\min_{|H|=j}\norm{B_Y}_2 .
\]
Lemma~\ref{squeeze} bounds this quantity by the minima of $\sum_i \chi(x_i)\omega_i(H)$ for $\chi=\chi_*$ and $\chi=1$, respectively. We treat the central parts of both sums together.

\subsection{Localization of the deletions}
Put $y=\sqrt N t$ and $M=\sqrt{hN}$. We have
\[
 \frac{x_i-x_l}{x_i+x_l}=\frac{y_i-y_l}{M(1-y_i y_l/M^2)},
 \qquad \chi_*(x_i)=1-y_i^2/M^2.
\]
For a lower bound retain only the central window. Here $|y_i|\le(1+o(1))R$. If $|y_l|>3R$, replace this deletion by a formal root at $y=0$. This decreases the factor: the old numerator is at least $(2-o(1))R$ and the denominator divided by $M$ is at most $1+O(R/M)$ since $|y_l|\le M$. Repeated formal roots are allowed only in this lower estimate. The other deleted nodes have coordinates $v_l=\sqrt N U(x_l)$ with $|v_l|\le4R$. Put $v_l=0$ for the formal roots. For the upper bound we will use only actual central deletions.

\subsection{Translation and change of scale}
Since $y(u)=u+c\epsilon u^2+d\epsilon^2u^3+\cdots$, expansion of the divided difference gives
\begin{align}
 \log\frac{y(u)-y(v)}{(u-v)(1-y(u)y(v)/M^2)}
 &=c\epsilon(u+v)+\epsilon^2[A(u^2+v^2)+Buv]\nonumber\\
 &\quad+O(\epsilon^3R^3).\label{pair}
\end{align}
The quadratic term from the numerator is $d(u^2+uv+v^2)-c^2(u+v)^2/2$ and the denominator adds $uv/h$. The divided difference extends across $u=v$. Analyticity in the two scaled variables makes the error uniform even at adjacent nodes. A zero factor remains zero.

For either choice of $\chi$,
\begin{equation}\label{node}
 W_i \chi(x_i)=\frac{e^{N\Phi_*}}{2\pi M}\Delta u_i\,e^{-u_i^2/2}
 \exp\{2c\epsilon u_i+O(\epsilon^2(1+u_i^2))\}.
\end{equation}
Indeed, combine Lemma~\ref{stir} with $\dd x/(2x)=\dd y/[M(1-y^2/M^2)]$ and $y'(u)=1+2c\epsilon u+O(\epsilon^2 u^2)$. Replacing the derivative of $u(s)$ times $1/N$ by the cell length costs a relative $O(N^{-2})$ by symmetric Taylor expansion.

To absorb both the linear drift and the change of curvature set
\[
 q=1-2Aj/N,\qquad \ell=q^{-1/2},\qquad \delta=c(j+2)\epsilon/q,
 \qquad u=\ell p+\delta,\quad v_l=\ell r_l+\delta .
\]
For large $N$, $q>0$ and Lemma~\ref{quad} applies. The terms $-qu^2/2+c(j+2)\epsilon u$ combine to $-p^2/2+q\delta^2/2$. Put
\[
 P(p)=\prod_{l=1}^j(p-r_l),\qquad
 D_N=\frac{e^{N\Phi_*}}{\sqrt{2\pi}M^{j+1}}.
\]
After division by $D_N$, the central sum is the quadrature of Lemma~\ref{quad} with each summand multiplied by $\exp(\Psi_i)$, where
\begin{align}
 \Psi_i={}&(j+1)\log\ell+q\delta^2/2+c\epsilon\sum_l v_l
 +A\epsilon^2\sum_l v_l^2+B\epsilon^2u_i\sum_l v_l\nonumber\\
 &+O\big(\epsilon^2(1+u_i^2)+j\epsilon^3R^3\big).\label{psi}
\end{align}
There are $j$ factors of $\ell$ from the differences and another from the cell length. Here $j\epsilon^3R^3=O(E)$: for $j\ge\log N$ use $j/\sqrt N\le C_0$, and otherwise use $(\log N)^{3/2}/\sqrt N=O(1)$.

\subsection{Why bounded norm ratios suffice}
For $|r_l|\le5R$ all terms in \eqref{psi} except $c\epsilon\ell S_1$ are bounded by a fixed constant, since $jR^2/N=O(1)$ and $\delta=O(1)$. By \eqref{first} and Lemma~\ref{quad} the central lower sum is at least
\begin{equation}\label{bootstrap}
 D_N L_j\exp\{(1-O(\epsilon R))\log(D(P)/L_j)-O(1)\}.
\end{equation}
At degree zero this follows directly. For the upper bound choose the roots from Lemma~\ref{lp}. They satisfy the bounded ratio assumption of Lemma~\ref{roots}, so \eqref{psi} is bounded and the central upper sum is $O(D_NL_j)$.

The nodes outside the window contribute negligibly for this choice. Indeed $|y_l|\le2R$ for the deleted nodes, and $|y_i|\ge R/2$ outside by local equivalence of coordinates and monotonicity of $y$. Thus every factor is at most $10|y_i|/M$. By Lemma~\ref{stir}, the ratio of the tail to $D_NL_j$ is bounded by
\[
 C N^{C+1}M \sup_{v\ge R/2}\frac{(10v)^j e^{-\gamma v^2}}{L_j}.
\]
For $j\ge1$ Lemma~\ref{roots} gives $L_j\ge c_4\sqrt j(j/(2e))^{j/2}$. For $v/\sqrt j$ sufficiently large the power divided by this lower bound costs at most $C\exp(\gamma v^2/2)$. Increasing $C_1$ makes the display $O(N^{-3})$, also for $j=0$. Comparing this competitor with \eqref{bootstrap} for a minimizing deletion set proves $D(P)=O(L_j)$ even after the formal replacements. Thus \eqref{second} applies on both sides.

\subsection{Collecting the coefficient}
We now have $S_1=O(\sqrt m)$ and $S_2=j^2/2+O(m)$. The constant terms in \eqref{psi} satisfy
\begin{align*}
 (j+1)\log\ell&=Aj^2/N+O(E),\\
 q\delta^2/2&=c^2j^2/(2N)+O(E),\\
 c\epsilon\sum_l v_l&=c\epsilon S_1+c^2j^2/N+O(E),\\
 A\epsilon^2\sum_l v_l^2&=Aj^2/(2N)+O(E).
\end{align*}
The last two identities use $\sum v_l=\ell S_1+j\delta$ and
$\sum v_l^2=\ell^2 S_2+2\ell\delta S_1+j\delta^2$, with $j^3/N^2=O(E)$.

The mixed term needs an average estimate. By Lemma~\ref{quad}, the normalized quadrature averages of $|u_i|$ and $u_i^2$ are $O(\sqrt m)$ and $O(m)$. Since $\sum v_l=O(\sqrt m+j^2/\sqrt N)$, the mean absolute value of the mixed term is
\[
 O\left(\frac{m+m^{5/2}/\sqrt N}{N}\right)=O(E).
\]
The variable remainder has the same bound. Both are bounded pointwise, hence $|e^v-1|\le C|v|$ on the relevant range transfers the estimate to the exponential. The central sum is consequently
\[
 D_N D(P)\exp\left\{\tfrac32(A+c^2)j^2/N+c\epsilon S_1+O(E)\right\}.
\]
Apply Lemma~\ref{translate} first to the minimizing set for a lower estimate and then to the nodal competitor for an upper estimate. The tail bound already proved gives
\[
 Z_{N-1-j}^{-1/2}=D_N L_j
 \exp\{\tfrac32(A+c^2)j^2/N+O(E)\}.
\]
Taking the inverse square proves \eqref{edge}. \hfill$\square$

\section{Comparison with Cauchy eigenvalues}\label{sec:spec}
Use $w_i=z'(s_i)/N$ and $K_N=(\sqrt{w_i w_l}/(x_i+x_l))$. For $z(s)=s$ this is the Hilbert matrix. Proposition~\ref{sand} gives a uniform $O(\log N)$ difference between $\log Z_k$ and $\log\lambda_{k+1}$, since $\max 2x_i/w_i=O(N)$ and $\lambda_1=O(1)$. The latter follows from entrywise comparison with a constant times the Hilbert matrix and Hilbert's inequality.

\subsection{The regular interior}
We state explicit sufficient conditions for bounded logarithmic error. These are separate from the assumptions of Theorem~\ref{main}.
\begin{proposition}
Let $s=k/N$ vary in a compact subinterval of $(0,1)$. Suppose $f_s$ is a density of mass $s$ on $[a_0,b_0]=z([0,1])$, bounded above by $g=(z^{-1})'$, equal to $g$ off an interval $[u_s,v_s]$ uniformly inside $(a_0,b_0)$. Assume a uniform positive lower bound and uniformly bounded variation for $f_s$. Suppose
\[
 2\int\log\frac{x+y}{|x-y|}f_s(y)\dd y=F'(s)
 \quad(u_s\le x\le v_s),\qquad
 \log\lambda_{k+1}(K_N)=-NF'(s)+O(1).
\]
Then $\log Z_k(X_N)=-NF'(s)+O(1)$ uniformly.
\end{proposition}
\begin{proof}
The lower bound follows from Proposition~\ref{sand}. For the upper bound let $Y$ invert the cumulative mass from the left, and take zeros $y_l=Y((l+1/2)/N)$ for $0\le l<k$. Use $\prod_l(x-y_l)/(x+y_l)$. Every node off the free interval is a zero by counting mass from the adjacent endpoint of the full interval and using $Ns=k$.

For $x=Y(v_0)$ on the free interval, split the numerator logarithm into $\log|v-v_0|$ and the log of the absolute divided difference of $Y$. The latter has uniformly bounded variation because the divided difference averages $Y'(v_0+t(v-v_0))$ over $0<t<1$, with $Y'$ bounded above and below and of bounded variation. The denominator logarithm has uniformly bounded variation too since $x$ stays away from zero. The summed midpoint error of each such term is bounded by its variation. For $\log|v-v_0|$ the nearest cells give a bounded upper error by scaling (a midpoint zero only improves it). The remaining errors are $O(l^{-2})$ at distance $l$ cells by the second derivative estimate. Thus the sum of log moduli is at most $-NF'(s)/2+O(1)$. Reciprocity doubles it in the separation ratio.
\end{proof}

\subsection*{The interval bound and the initial rate}
For $0<a_0<b_0$ let $I=[a_0,b_0]$, $\alpha=a_0/b_0$. Use the parameter convention
\[
 \K(\mathfrak m)=\int_0^{\pi/2}\frac{\dd t}{\sqrt{1-\mathfrak m\sin^2 t}},
 \qquad \mu(\alpha)=\frac{\pi}{2}\frac{\K(1-\alpha^2)}{\K(\alpha^2)} .
\]
In \cite{BT} the elliptic integral is written with the modulus as argument. Beckermann and Townsend \cite[Corollary 3.2 and the paragraph following it]{BT}, with reflection of the two sets, give for $k\ge1$
\begin{equation}\label{BTbound}
 Z_k(X_N)\le Z_k(I,-I)
 \le 4\exp\left(-\frac{\pi^2 k}{\mu(\alpha)}\right)
 \le 4\exp\left(-\frac{\pi^2 k}{\log(4/\alpha)}\right).
\end{equation}
Here $I$ is the full grid interval. The first inequality is restriction. The last uses $\mu(\alpha)\le\log(4/\alpha)$. Combining with Proposition~\ref{sand} bounds $\lambda_{k+1}/\lambda_1$ for $k<N$.

To identify the sharper exponent put $\delta_0=2\sqrt\alpha/(1+\alpha)$ and $\mathfrak p=1-\delta_0^2=((1-\alpha)/(1+\alpha))^2$. Landen's formulas give
\[
 \K(\mathfrak p)=\tfrac12(1+\alpha)\K(1-\alpha^2),\qquad
 \K(1-\mathfrak p)=(1+\alpha)\K(\alpha^2).
\]
Taking the quotient gives $\mu(2\sqrt\alpha/(1+\alpha))=\mu(\alpha)/2$. Thus the upper-end rate of \cite{grid} satisfies
\[
 \tau(0)=2\pi\frac{\K(\alpha^2)}{\K(1-\alpha^2)}
 =\frac{\pi^2}{\mu(\alpha)}=\pi\frac{\K(1-\mathfrak p)}{\K(\mathfrak p)}.
\]
It agrees with the elliptic exponent in \eqref{BTbound}. The last, elementary bound generally loses some of that rate. This comparison requires $a_0>0$ and concerns the initial rate. It does not describe the near-full-degree correction.

\subsection{Why the critical term cancels}
We use the small-mass spectral input of \cite{grid}, in particular the subsection on the last level. To separate this dependence from Theorem~\ref{main}, we state exactly what is required.
\begin{corollary}\label{ratio}
Under the hypotheses of Theorem~\ref{main}, set $\kappa=2h$, $V_*=2\Phi_*$ and $\bar q=(j+1/2)/N$. Suppose the small-mass energy is
\[
 \mathcal F(\bar q)=\bar q V_*+\bar q^2\{\tfrac12\log(\bar q/\kappa)-\tfrac34+P_0(\bar q)\},
\]
where $P_0$ is analytic with $P_0(0)=0$. More precisely, assume this is the maximum over measures of mass $\bar q$ of
\[
 \int 2\Phi(x)\dd\eta(x)+
 \iint\log\left|\frac{x-x'}{x+x'}\right|\dd\eta(x)\dd\eta(x'),
 \qquad 0\le\eta\le g(x)\dd x.
\]
Assume the maximizer in $U=\sqrt{\bar q/2}\,v$ after normalization to mass one has uniformly bounded support and first two moments $O(\sqrt{\bar q}),1+O(\sqrt{\bar q})$. Finally suppose, uniformly in our range,
\[
 \lambda_{N-j}(K_N)=(2\pi)^{3/2}\frac{(N\kappa)^{j+1/2}}{j!}
 \exp\{-NV_*-N(\bar q^2P_0(\bar q))'+O(m/N)\},
\]
where the prime differentiates in $\bar q$. Then
\begin{equation}\label{compared}
 \frac{Z_{N-1-j}(X_N)}{\lambda_{N-j}(K_N)}
 =\frac{\sqrt{hN}}{2\sqrt\pi}\frac{j!}{2^jL_j^2}
 \left(1+O_{z,C_0}(m^{3/2}/N)\right)
 \asymp\sqrt{\frac{N}{j+1}} .
\end{equation}
\end{corollary}
\begin{proof}
Write $\xi=\sqrt{\bar q/2}$ and $\mathfrak m_l=\int v^l\dd\nu(v)$ for the rescaled probability measure. Substitution in the pair expansion \eqref{pair}, now with $U=\xi v$, gives, after subtracting $\bar q V_*+\bar q^2\log(\bar q/\kappa)/2$ and dividing by $\bar q^2$,
\[
 \mathcal L_0(\nu)+2c\xi \mathfrak m_1+\xi^2(2A \mathfrak m_2+B \mathfrak m_1^2)+O(\xi^3),
 \quad
 \mathcal L_0(\nu)=-\mathfrak m_2/2+\iint\log|v-w|\dd\nu(v)\dd\nu(w).
\]
Completing the square shows that the maximum of the first two terms is $-3/4+2c^2\xi^2$, attained by translating the radius-two semicircle by $2c\xi$. Indeed the centered semicircle has variance one and logarithmic potential $v^2/4-1/2$ on $[-2,2]$ by integration of its Cauchy transform $(z-\sqrt{z^2-4})/2$ with the square root asymptotic to $z$. The potential minus $v^2/4$ decreases outwards, giving the equilibrium inequality. After restoring mass the translated competitor has density $O(\sqrt{\bar q})$ on an interior compact set and is admissible. Comparing this lower test with the maximizing measure using its assumed moments yields
\[
 P_0(\bar q)=2(A+c^2)\xi^2+O(\xi^3),\qquad P_0'(0)=A+c^2.
\]
Analyticity gives $N(\bar q^2P_0)'=\beta j^2/N+O(m/N+m^3/N^2)$. The last error is $O(m/N)$ in the stated range. The common exponential cancels in \eqref{edge}, and Lemma~\ref{roots} gives the order in \eqref{compared}.
\end{proof}

\section{Finite tests and reproducibility}\label{sec:num}
We distinguish bounds on the finite minimax value from numerical evaluation of its asymptotic approximation. This matters when a promising set of deletions has been found by a heuristic.

\subsection{A two-sided check on a proposed subset}
A subset gives a lower bound by restriction. For an upper bound the same rational function must be tested at \emph{every} omitted node. This check can be done with rational arithmetic on rational grids.
\begin{proposition}\label{cert}
For a proposed subset $Y$ of size $k+1$ choose any strictly positive vector $v$. Let $a_-,a_+$ be the minimum and maximum of $d_i(C_Yv)_i/v_i$ on $Y$. If the function $r$ in \eqref{trial} satisfies $a_+|r(x)|\le1$ on $X\setminus Y$, then
\[
 a_+^{-2}\le Z_k(X)\le a_-^{-2}.
\]
\end{proposition}
\begin{proof}
The Perron root is at most $a_+$ by the positive vector bound, so the lower estimate follows from Lemma~\ref{sub}. On $Y$ the modulus is the reciprocal of the corresponding ratio. The omitted-node hypothesis therefore implies $|r|\le1/a_-$ throughout $X$. Reciprocity gives the upper bound.
\end{proof}

For the Hilbert grid use $x_i=i+1/2$ by scale invariance. Write $H$ for the omitted indices. The inputs to the integer computation are
\[
 d_i=\frac{(N+i)!\prod_{l\in H}|i-l|}
 {(i!)^2(N-1-i)!\prod_{l\in H}(i+l+1)},
\]
\[
 |r(x_h)|=\left|\prod_{i\in Y}\frac{i-h}{i+h+1}
 \frac{\sum_{i\in Y}v_i/(i-h)}{\sum_{i\in Y}v_i/(i+h+1)}\right|
 \quad(h\in H).
\]
The first formula removes the omitted factors from the full grid. The second follows by factoring both products in \eqref{trial}. The code uses $v_i=d_i u_i$ up to a common scale, with positive integers $u_i$ obtained by rounded iteration. Only the final rational inequalities are needed for the certificate.

\subsection{Results}
Let $Z^{(0)}$ denote the prefactor in \eqref{hilb} and $Z^{(1)}=Z^{(0)}\exp(-9\sqrt2 j^2/(32N))$. Table~\ref{table} uses the finite computations underlying Figure~\ref{fig}.

\begin{table}[ht]
\centering
\caption{Ratios on the Hilbert grid. Both columns for a given $N$ use the same finite value.}\label{table}
\begin{tabular}{r rr rr}
\toprule
&\multicolumn{2}{c}{$N=256$}&\multicolumn{2}{c}{$N=1024$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$j$&$Z/Z^{(0)}$&$Z/Z^{(1)}$&$Z/Z^{(0)}$&$Z/Z^{(1)}$\\
\midrule
0&0.996892&0.996892&0.999223&0.999223\\
2&0.982634&0.988760&0.997892&0.999444\\
4&0.970448&0.994875&0.992435&0.998622\\
8&0.886055&0.978691&0.974041&0.998559\\
12&0.786586&0.983812&0.941650&0.995820\\
16&0.646600&0.962443&0.898969&0.992955\\
\bottomrule
\end{tabular}
\end{table}

For all twelve subsets the integer tests verify $a_+/a_-<1+10^{-11}$ and the omitted-node inequalities. Thus the ratio of the two bounds for $Z$ is less than $1+2.1\cdot10^{-11}$. The displayed ratios also use numerical Gaussian constants. To compute $L_{2a}$ we solve the first variation equations $\E[\operatorname{sgn}(P(G))G^{2l}]=0$ for $0\le l<a$ using positive ordered roots and their reflections. These equations suffice by convexity. Integration by parts reduces the equations to Gaussian distribution values and weighted odd powers of the positive roots. The numerical solution and the asymptotic remainder are outside the scope of the integer certificates.

\subsection{A comparison away from the edge}
To compare with the near-full-degree results, we also computed six interior examples at $N=200$. We used $z(s)=z_0+s$ and weights $1/N$, so $K_{il}=1/(i+l+1+2Nz_0)$. The last column measures the factor by which the displacement bound $\lambda_{k+1}\le\lambda_1 Z_k$ exceeds the computed eigenvalue.
\begin{center}
\begin{tabular}{r r r r r}
\toprule
$z_0$&$k$&$\log Z_k$&$\log\lambda_{k+1}$&$\lambda_1 Z_k/\lambda_{k+1}$\\
\midrule
0&40&$-74.984014$&$-75.424281$&3.5322\\
0&100&$-245.656475$&$-246.493234$&5.2510\\
0&160&$-478.534436$&$-479.743305$&7.6181\\
$1/5$&40&$-124.996666$&$-125.937229$&2.1602\\
$1/5$&100&$-333.869725$&$-334.930718$&2.4367\\
$1/5$&160&$-589.499920$&$-590.854900$&3.2694\\
\bottomrule
\end{tabular}
\end{center}
For these subsets the same rational tests succeed with the same tolerance after replacing each sum $i+l+1$ in the Cauchy kernel by $i+l+1+2Nz_0$. The eigenvalues were computed separately by Householder tridiagonalization and Sturm bisection at 1536 and 2048 bits, with a double-precision search in the log parameter. The results agree to the digits displayed. This is a stability check, with no certified error bound for the eigenvalues.

At $N=100$ on the Hilbert grid the differences $\log Z_k-\log\lambda_{k+1}$ for $k=50,51,52,53$ were respectively
\[
 0.778589,\qquad 0.792965,\qquad 0.841352,\qquad 0.782542 .
\]
The four subsets passed the same integer tests. The differences fluctuate across adjacent degrees. Whether this bounded difference has a smooth limiting profile as $N$ grows remains open here. These four observations at one size cannot decide that question.

\appendix
\section{Alternation on a finite reflected grid}\label{app:finite}
Here we supply the existence step in Lemma~\ref{sub}. We need only a single alternating quotient. Its optimality among all rational competitors follows from the interpolation bound in that lemma.

Write $I=[\min X,\max X]$. Among monic polynomials $P$ with $k$ roots in $I$, counted with multiplicity, minimize
\[
 t=\max_{x\in X}|P(x)/P(-x)|.
\]
Compactness gives a minimizer, and $t>0$ since $|X|>k$. The case $k=0$ is immediate. This minimum remains minimal against arbitrary monic perturbations of degree $k$ with nonzero denominator on $X$. Indeed each complex root $z$ can be replaced by $|z|$ since
\[
 \frac{|x-z|}{|x+z|}\ge\frac{|x-|z||}{x+|z|}\qquad(x>0,\ x+z\ne0).
\]
Projecting $|z|$ onto $I$ further decreases or preserves every factor by monotonicity on either side of $x$.

The active nodes are those attaining $t$. Suppose that the signs of $P$ on this ordered list change fewer than $k$ times. Choose a real polynomial $S$ of degree at most $k-1$ with one simple root between the squares of each successive pair of active nodes where the sign changes, and no other roots. Choose its overall sign so that $xS(x^2)$ has sign opposite to $P(x)P(-x)$ at every active node. This is possible because $P(-x)$ has constant sign there.

The linear map
\[
 H\longmapsto H(x)P(-x)-P(x)H(-x),\qquad \deg H<k,
\]
is onto the odd polynomials of degree at most $2k-1$. Both spaces have dimension $k$, and the kernel is zero since $P(x)$ and $P(-x)$ are coprime and hence a kernel element is divisible by $P$. Choose $H$ mapping to $xS(x^2)$. At every active node
\[
 \left.\frac{d}{d\varepsilon}\log\left|
 \frac{(P+\varepsilon H)(x)}{(P+\varepsilon H)(-x)}\right|\right|_{\varepsilon=0}
 =\frac{xS(x^2)}{P(x)P(-x)}<0 .
\]
For small positive $\varepsilon$ all active values decrease, all other values stay below $t$, and the denominators stay nonzero by finiteness. This contradicts minimality. Selecting one node from each of $k+1$ successive sign blocks proves the assertion.

\section*{Verification and use of AI}
ChatGPT assisted with mathematical development, writing and computation. Claude reviewed the square-root-scale proof in Sections~3--5 of version 4, the comparison in Section~6.2 under its stated assumptions, and Proposition~\ref{cert}. Claude reran the integer tests for $(N,j)=(256,8),(256,16)$, compared them with an independent floating-point calculation and checked the statement of \cite[Lemma 2]{Moussa}. Claude also checked the changes from version 4 to version 5, including the elliptic rate comparison and the adjacent-degree data. Claude did not verify the imported results of \cite{grid} or the proofs in \cite{BG,BT,Moussa}. Claude checked the direct proof of Lemma~\ref{sub} and Appendix~\ref{app:finite} in version 6. This work has not undergone formal verification or external peer review.


\begin{thebibliography}{99}
\bibitem{BG} B. Beckermann and A. Gryson, Extremal rational functions on symmetric discrete sets and superlinear convergence of the ADI method, \emph{Constr. Approx.} \textbf{32} (2010), \href{https://doi.org/10.1007/s00365-010-9087-6}{doi:10.1007/s00365-010-9087-6}.
\bibitem{BK} B. Beckermann and A. B. J. Kuijlaars, Superlinear CG convergence for special right-hand sides, \emph{Electron. Trans. Numer. Anal.} \textbf{14} (2002), 1--19.
\bibitem{BT} B. Beckermann and A. Townsend, On the singular values of matrices with displacement structure, \href{https://arxiv.org/abs/1609.09494}{arXiv:1609.09494}.
\bibitem{Cheney} E. W. Cheney, \emph{Introduction to Approximation Theory}, McGraw-Hill, New York, 1966.
\bibitem{IT} M.-P. Istace and J.-P. Thiran, On the third and fourth Zolotarev problems in the complex plane, \emph{SIAM J. Numer. Anal.} \textbf{32} (1995), 249--259, \href{https://doi.org/10.1137/0732009}{doi:10.1137/0732009}.
\bibitem{LevinSaff} A. L. Levin and E. B. Saff, Optimal ray sequences of rational functions connected with the Zolotarev problem, \emph{Constr. Approx.} \textbf{10} (1994), 235--273, \href{https://doi.org/10.1007/BF01263066}{doi:10.1007/BF01263066}.
\bibitem{FT} D. Fortunato and A. Townsend, Fast Poisson solvers for spectral methods, \href{https://arxiv.org/abs/1710.11259}{arXiv:1710.11259}.
\bibitem{Gonchar} A. A. Gonchar, Zolotarev problems connected with rational functions, \emph{Math. USSR-Sb.} \textbf{7} (1969), 623--635.
\bibitem{Gryson} A. Gryson, \emph{Minimisation d'\'energie sous contraintes. Applications en alg\`ebre lin\'eaire et en contr\^ole lin\'eaire}, doctoral thesis, Universit\'e Lille 1, 2009.
\bibitem{survey} D. S. Lubinsky, A survey of weighted polynomial approximation with exponential weights, \emph{Surv. Approx. Theory} \textbf{3} (2007), 1--105.
\bibitem{LS} D. S. Lubinsky and E. B. Saff, \emph{Strong Asymptotics for Extremal Polynomials Associated with Weights on R}, Lecture Notes in Mathematics 1305, Springer, 1988, \href{https://doi.org/10.1007/BFb0082413}{doi:10.1007/BFb0082413}.
\bibitem{Moussa} J. E. Moussa, Minimax separation of the Cauchy kernel, \href{https://arxiv.org/abs/1909.06911}{arXiv:1909.06911v2}.
\bibitem{grid} S. Zhanakhmetov, The full spectrum of Cauchy matrices on analytic midpoint grids, \href{https://hexagonmath.org/2612.13002}{Hexagon 2612.13002}.
\end{thebibliography}
\end{document}